\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\usepackage[letterpaper,textwidth=6.16in,textheight=8.94in,top=1.06in,headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{newtxtext,newtxmath}
\usepackage[scaled=.91]{inconsolata}
\usepackage{microtype,booktabs,enumitem,xcolor,fancyhdr,titlesec,array}
\definecolor{ink}{HTML}{16344C}
\definecolor{accent}{HTML}{006763}
\usepackage[colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Linear Forms with Curve-Period Coefficients and Separation of Digit Blocks},
  pdfauthor={Mick Darling},pdfsubject={Diophantine approximation and digit complexity}]{hyperref}
\pdftrailerid{}
\titleformat{\section}{\Large\bfseries\color{ink}}{\color{accent}\thesection}{.6em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt}{4pt}
\newtheorem*{thmb}{Theorem B}
\newtheorem*{thma}{Theorem A}
\newtheorem{corollary}{Corollary}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\CP}{\mathcal C}\newcommand{\eps}{\varepsilon}
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\dist}[1]{\big\|#1\big\|_{\R/\Z}}
\newcommand{\denktas}{K\"oksal Berkay Denkta\c{s}}
\newcommand{\spn}{\operatorname{span}_{\Q}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{23}{26}\selectfont\bfseries\color{ink} Linear Forms with Curve-Period Coefficients\\
and Separation of Digit Blocks\par}
\vspace{10pt}
{\large Mick Darling}\quad\textperiodcentered\quad Dollhouse Research\\[3pt]
{\small\href{https://orcid.org/0009-0008-7116-1393}{ORCID 0009-0008-7116-1393}\quad\textperiodcentered\quad 16 December 2026}
\end{center}
\noindent{\color{accent}\rule{\linewidth}{.7pt}}
\begin{list}{}{\leftmargin=1.25em\rightmargin=1.25em\topsep=5pt}
\item\small
\textbf{\color{ink}Abstract.}
For fixed real curve-period coefficients $a_i$, consider $L=\sum_i a_i u_i-p\ne0$ with nonzero signed integers $u_i$ and an integer $p$. Let $H$ be the largest absolute coordinate and $c_S(m)$ the part of $m$ prime to a fixed finite set $S$. For every $\eta>0$ we prove $|L|\prod_i c_S(|u_i|)>H^{-\eta}$ for large $H$, allowing rational dependence. If the rational span of the coefficients omits one and $p\ne0$, the right side gains the full $S$-part of $|p|$. We descend through the exceptional subspaces in OpenAI's curve-period Subspace Theorem. Applications include separation for unequal powers of two fixed bases, bounds on common blocks of two constants, and superlinear complexity for bounded mixed radices encoded by radix and digit. In a fixed base, the minimum number of mismatches in the first $N$ digits of an irrational real curve period against all words of factor complexity at most $Ck$ grows faster than $\log N$ for every fixed $C\ge1$.
\end{list}
\section{A cofactor bound for one linear form}\label{sec:main}
Write $\CP$ for the real elements of the curve-period field of OpenAI~\cite{oai}.
For a finite set $S$ of primes and a positive integer $m$, write
\[
 s_S(m)=\prod_{\ell\in S}\ell^{v_\ell(m)},\qquad c_S(m)=m/s_S(m).
\]
Thus a multiplier supported on $S$ costs just one in the product below.

\begin{thmb}[Cofactor descent]
Fix a finite family $(a_i)_{i\in I}$ in $\CP$, a finite set $S$ of primes and $\eta>0$.
For $u_i\in\Z\setminus\{0\}$ and $p\in\Z$ put
\[
 L=\sum_{i\in I}a_i u_i-p,\qquad H=\max(\|u\|_\infty,|p|).
\]
Whenever $L\ne0$ and $H$ is sufficiently large,
\begin{equation}\label{basic}
 |L|\prod_{i\in I}c_S(|u_i|)>H^{-\eta}.
\end{equation}
This includes $p=0$ and allows rationally dependent coefficients.
If $1\notin\spn\{a_i:i\in I\}$ and $p\ne0$, we have the stronger bound
\begin{equation}\label{strong}
 |L|\prod_{i\in I}c_S(|u_i|)>H^{-\eta}s_S(|p|).
\end{equation}
The thresholds depend only on the fixed data.
\end{thmb}

\topic{Why the span matters}
Take $(a_1,a_2)=(1,1/2)$, $u=(2^n,1)$, $p=2^n$ and $S=\{2\}$.
Then $H=2^n$ and the left side of \eqref{strong} is $1/2$.
The right side is $2^{n(1-\eta)}$, unbounded for $0<\eta<1$.
Here the first coordinate cancels the target exactly, leaving a fixed nonzero error.

\newpage
\section{How digit repetitions led to the descent}\label{sec:history}

\topic{Prior work on Theorem A}
\denktas{}~\cite{denktas} already formalized the three-coordinate implication
\[
  \text{curve-period Subspace Theorem}\quad\Longrightarrow\quad
  p_b(k)/k\longrightarrow+\infty
\]
for the length-$k$ factor count of every irrational real curve period.
His commit \lean{d1dd22fc} in \lean{KoksalBerkay/automatic-irrationality-exponents}
is dated 13 December 2026, 14:28 UTC, three days before our 16 December formalization.
The proof in \lean{lean/CurvePeriodComplexity.lean} takes the Family 382
statement as an explicit hypothesis. It already treats both growing and bounded
gaps. His \lean{lean/WindowedPeriodicDeviation.lean} also gives unbounded
deviation from fixed periods on proportional windows. The repository associated with Zenodo 25157059 records both results under the broader title of a study of automatic sequences.
We claim no priority for the factor-count implication or its method.

\subsection{The cost of combining two powers}
Our starting point was the two-coordinate estimate of Darling~\cite[eq.~(4)]{darling}.
Fix an irrational $x\in\CP$. Let the same $k$ digits occur at $i$ and $j=i+s$ in its base-$b$ expansion, $s>0$.
The usual floor subtraction gives an integer $p=\lfloor b^j x\rfloor-\lfloor b^i x\rfloor$
with $|(b^j-b^i)x-p|<b^{-k}$. Treating the difference as a single
denominator $q=b^i(b^s-1)$, with $S$ containing the primes of $b$, gives
for large $j$ and $p\ne0$
\[
 k+\log_b s_S(|p|)+\log_b s_S(b^s-1)<s+\eps j .
\]
The uncontrolled term $s$ can be comparable with $j$. Keeping $b^j$ and $b^i$
as separate coordinates lets the finite-place factors cancel both powers.
This is the three-coordinate argument of Adamczewski and Bugeaud for algebraic
irrationals~\cite{ab}, here with OpenAI's curve-period input~\cite{oai}.

We first formalized that argument for one base. The proof gave a bound on
each collision before we counted factors. We kept the resulting first-repeat
limit explicit and used distinct factors in disjoint windows to compare the
digits with \emph{every} word of bounded linear complexity. This comparison
allows a different minimizing word at each prefix length.

\subsection{From planes to rational subspaces}
Our first proof treated exceptional planes by bounding the ratio $b^j/b^i$.
For unrelated multipliers a bounded ratio leaves infinitely many possibilities.
What survives is the rational equation of the plane. Solving it removes a
coordinate, and recording which coordinate carries the numerator weight
gives Theorem B. Thus the order of development was A, then B. We present
the general descent first and return to the original proof in Section~\ref{sec:A}.

Kosters~\cite{kosters} treats a product of distances with one shared multiplier
and an independence hypothesis. Here one distance involves several signed
multipliers, each with its own cofactor. For algebraic approximation to
combinations of $S$-units under different hypotheses see Nair, Kumar and
Rout~\cite{nair}. Our contribution is the precise weighted consequence and its
applications. The rational descent itself is a standard Subspace Theorem argument.

\topic{Different quantifiers in the companion paper}
In Paper 1~\cite{paperone} we use a quantitative exclusion of approximation
tuples (Theorem C) to bound the number of adjacent changes from below
by a constant times $(\log N)^{5/4}/(\log\log N)^{3/4}$ for $\pi$ (Theorem D), with
one constant and threshold for all integer bases. Its Hamming estimate uses two aligned templates at each scale. Theorem A fixes the base and gives a qualitative
bound for a larger class. We obtain no effective last exception, positive
density of errors, digit frequencies or normality.

\newpage
\section{Proof of Theorem B}\label{sec:descent}
The curve-period field of~\cite{oai} is generated over $\overline{\Q}$ by iterated integrals
on smooth affine curves over $\overline{\Q}$ along piecewise $C^1$ paths with
algebraic endpoints. We use its intersection $\CP$ with $\R$.
Normalize $|\ell|_\ell=\ell^{-1}$ and put $f(t)=\prod_{\ell\in S}|t|_\ell$
for $t\in\Z$. Then $0\le f(t)\le1$, and for $t\ne0$,
\[
 f(t)=1/s_S(|t|),\qquad |t|f(t)=c_S(|t|)\ge1.
\]
We keep the product definition at zero, including the empty product.

\topic{The finite cover}
We use \lean{integer_subspace} of OpenAI~\cite{oai} with identity forms at
all finite places. For $d\ge2$, independent linear forms $A_1,\dots,A_d$
with coefficients in $\CP$ and fixed $\eta>0$, the nonzero $z\in\Z^d$ with
\begin{equation}\label{cover}
 \prod_{i=1}^d |A_i(z)|\prod_{i=1}^d f(z_i)\le\|z\|_\infty^{-\eta}
\end{equation}
lie in finitely many proper rational subspaces. The independence here is
that of the rows of the matrix of forms.

\topic{Two choices of weight}
Start with $z=(u,p)$, $F(z)=L$ and distinguished coordinate $j$ at $p$.
Give each ordinary coordinate weight $w_i=c_S(|z_i|)$.
In the basic case give $p$ weight $1$. In the strengthened case give $p$
weight $f(p)$ and retain it throughout. A failure of the desired conclusion is
\begin{equation}\label{bad}
 0<|F(z)|,\qquad |F(z)|\prod_i w_i\le H^{-\eta},\qquad H=\|z\|_\infty .
\end{equation}
At each step the distinguished coefficient $\alpha_j$ of $F$ is nonzero
and $w_j\ge f(z_j)$. All other coordinates are nonzero and carry their original
cofactors. In the basic case every weight is at least one.

\topic{Projection}
In dimension at least two, replace row $j$ of the identity by $F$. The determinant is $\alpha_j$.
The product on the left of \eqref{cover} is exactly
$|F(z)|f(z_j)\prod_{i\ne j}c_S(|z_i|)$, so \eqref{bad} gives the finite cover.
For each subspace containing a failure choose a rational equation
$\sum r_i z_i=0$ with some $r_k\ne0$. Deleting $k$ gives
\[
 z_k=\sum_{i\ne k}q_i z_i,\quad q_i=-r_i/r_k,\qquad
 \alpha'_i=\alpha_i+q_i\alpha_k,\qquad
 H'\le H\le\Big(1+\sum_{i\ne k}|q_i|\Big)H'.
\]
The remaining coordinates are still integers. The restricted form has the
same value, and deleting a weight at least one preserves \eqref{bad} since
$H^{-\eta}\le(H')^{-\eta}$.

In the basic case delete $j$ if $r_j\ne0$. Choose any nonzero restricted
coefficient as the new pivot, which exists by the failure on this subspace.
Its weight dominates $f$. If $r_j=0$, delete another coordinate and keep
$\alpha_j$ unchanged. In the strengthened case $p\ne0$, so the equation
cannot involve only $p$. Delete an ordinary coordinate. With
$V=\spn\{a_i\}$ all ordinary coefficients stay in $V$ and the coefficient
of $p$ stays in $-1+V$, hence is nonzero.

\topic{Termination}
On a line, $F=\alpha_j z_j\ne0$ implies
$|F|w_j\ge|\alpha_j||z_j|f(z_j)\ge|\alpha_j|>0$.
Thus failures have bounded height. Induction on the number of coordinates,
using the fixed height comparison on each of finitely many subspaces, bounds
all failures. This proves both assertions.\hfill$\square$

\newpage
\section{Two bases and two constants}\label{sec:pairs}
For $t\in\R$ put $\dist{t}=\min_{p\in\Z}|t-p|$.
Work first with positive integers $U,V$ and $M=\max(U,V)$.
For any fixed bases $b_i\ge2$, Theorem B applies with $u_i=\pm b_i^{n_i}$
by taking $S$ to contain all prime factors of the bases. Every cofactor then
equals one. For two terms we can also remove $p$ from the height.

\begin{corollary}[Pairs and unequal powers]\label{pair}
Fix $x,y\in\CP$, a finite prime set $S$ and $\eta>0$.
For all sufficiently large $M$ and every $p\in\Z$ with $Ux-Vy-p\ne0$,
\begin{equation}\label{pairineq}
 |Ux-Vy-p|\,c_S(U)c_S(V)>M^{-\eta}.
\end{equation}
For $S$-smooth $U,V$ both cofactors disappear. In particular, for irrational
$x\in\CP$, fixed integer bases $b,c\ge2$ and $i,j\ge0$ with $b^j\ne c^i$,
\[
 \dist{(b^j-c^i)x}>\max(b^j,c^i)^{-\eta}
\]
once the maximum is sufficiently large.
\end{corollary}
\begin{proof}
If the error exceeds one, \eqref{pairineq} holds for $M>1$. Otherwise
$|p|\le M(|x|+|y|)+1\le M^2$ eventually. Use \eqref{basic} with coefficients
$(x,y)$, multipliers $(U,-V)$ and exponent $\eta/2$. The height is between
$M$ and $M^2$. Now take $y=x$ and use the union of the prime divisors of
$b$ and $c$ for $S$. Irrationality excludes equality to an integer for unequal powers.
\end{proof}

\topic{What two-base separation compares}
The bound concerns the two shifted fractional parts on the circle.
For example, in bases $2$ and $4$ it applies when $j\ne2i$, even though the
bases are multiplicatively dependent. It bounds the length of a common
prefix when the two tails are read in a \emph{common} radix $d\ge2$.
Indeed a shared prefix of length $k$ puts both in one interval of length $d^{-k}$,
so $k\log d<\eta\log M$. Equal strings of digit labels read in two
different radices need not have this implication.

\begin{corollary}[Cross-constant blocks]\label{cross}
Fix $x,y\in\CP$ and an integer base $b\ge2$. For each $\eps>0$ and all
sufficiently large $m=\max(i,j)$, equal length-$k$ blocks starting at $j$ in
$x$ and $i$ in $y$ satisfy $k<\eps m$, provided
\begin{equation}\label{test}
 b^j x-b^i y\notin\Z .
\end{equation}
This includes $(\pi,\log 2)$ and $(\pi,\arctan(1/2))$ with the same test.
\end{corollary}
\begin{proof}
Use $d_n(x)=\lfloor b^{n+1}x\rfloor-b\lfloor b^n x\rfloor$ for $n\ge0$.
The two fractional parts lie in one half-open $b$-adic interval of length
$b^{-k}$. Thus with $p=\lfloor b^j x\rfloor-\lfloor b^i y\rfloor$,
\[
 b^{-\eps m}<|b^j x-b^i y-p|<b^{-k}
\]
by \eqref{pairineq} for the primes dividing $b$ and the test \eqref{test}.
\end{proof}

For different fixed bases the analogous distance test is
$a_1 b_1^{n_1}-a_2 b_2^{n_2}\notin\Z$.
For $\pi$ and $\log 2$, the algebraic independence input used by
Kosters~\cite{kosters} would exclude such an integer relation.
This is an external observation. Both named Lean results retain \eqref{test}.

\newpage
\section{Mixed radices}\label{sec:mixed}
Let $(r_n)_{n\ge0}$ be integers at least two. Set
\[
 Q_0=1,\qquad Q_j=\prod_{n<j}r_n,\qquad
 e_n=\lfloor Q_{n+1}x\rfloor-r_n\lfloor Q_nx\rfloor,\qquad w_n=(r_n,e_n).
\]
Since $e_n=\lfloor r_n\{Q_nx\}\rfloor$, where braces denote fractional part,
we have $0\le e_n<r_n$. For a word $v$ on a finite alphabet write $p_v(k)$
for the number of distinct contiguous length-$k$ factors in the whole word.
The Lean encoding of $w$ pairs two natural numbers injectively.

\begin{corollary}[Mixed blocks and complexity]\label{mixed}
Let $x\in\CP$ be irrational. Suppose a fixed finite prime set $S$ satisfies
\begin{equation}\label{small}
 \log c_S(Q_j)=o(\log Q_j).
\end{equation}
Uniformly over $i<j$ and $k$ with $w_{i+t}=w_{j+t}$ for $0\le t<k$,
\begin{equation}\label{mixedlog}
 \log\!\left(Q_{j+k}/Q_j\right)=o(\log Q_j)\qquad(j\to\infty).
\end{equation}
If also $r_n\le D$ for every $n$, then every such repeat has $k=o(j)$,
and $p_w(k)/k\to+\infty$ as $k\to\infty$.
\end{corollary}
\begin{proof}
Put $T=Q_{j+k}/Q_j$. Equality of the radices gives $T=Q_{i+k}/Q_i$.
Writing $z_n=\{Q_nx\}$, we have $r_nz_n=e_n+z_{n+1}$.
Subtract at the two starts and iterate. Equality of the digits cancels the
integer terms at each step, so
\[
 T(z_j-z_i)=z_{j+k}-z_{i+k},\qquad
 |(Q_j-Q_i)x-p|<T^{-1},
 \quad p=\lfloor Q_jx\rfloor-\lfloor Q_ix\rfloor .
\]
Since $Q_j>Q_i$, irrationality excludes a zero error.
For arbitrary $\delta>0$, Corollary~\ref{pair} and $Q_i\mid Q_j$ give eventually
\[
 Q_j^{-\delta}<T^{-1}c_S(Q_j)c_S(Q_i)
       \le T^{-1}c_S(Q_j)^2 .
\]
Thus $\log T<\delta\log Q_j+2\log c_S(Q_j)$. Apply \eqref{small} and let
$\delta$ tend to zero. Both cutoffs are independent of the earlier start and the block length.

Under the upper bound on the radices we have $k\log 2\le\log T$ and
$\log Q_j\le j\log D$. Hence $k=o(j)$ uniformly. The alphabet is finite.
Fix an integer $A\ge1$ and choose a cutoff $J$ beyond which all repeats have
$k<j/(2A)$. If $p_w(k)\le Ak$, the $Ak+1$ starts from $J$ through $J+Ak$
give a repeat by pigeonhole. Then $2Ak<j\le J+Ak$, impossible for large $k$.
\end{proof}

\topic{Scope of the encoding}
For bounded radices one can always take the primes up to $D$ in \eqref{small}.
For instance, an arbitrary schedule of radices $2$ and $3$ has $c_{\{2,3\}}(Q_j)=1$.
Even there a zero digit at radix two and a zero digit at radix three represent
different letters. Their underlying intervals have different lengths. A match
of digits alone does not justify the telescoping identity used above.

The logarithmic assertion also permits unbounded schedules. For example, take
$r_n=2^{n+1}$ and $S=\{2\}$. Then \eqref{small} holds, but the word of pairs
has infinitely many different letters. This illustrates why the factor-count
assertion is stated for a bounded schedule.

\newpage
\section{The single-base theorem}\label{sec:A}
Use the floor digits of Section~\ref{sec:pairs}. Position zero is the first
fractional digit, also for negative $x$. The convention selects the terminating
expansion at radix rationals. Write $d(x)=(d_n(x))_{n\ge0}$, $p_b(k)=p_{d(x)}(k)$
and
\[
 r_b(k)=\min\{j:\exists\,0\le i<j,\ d_{i+t}(x)=d_{j+t}(x)
                              \text{ for all }0\le t<k\}.
\]
This is the second start, with overlap permitted. It counts the initial
distinct factors as in Nicholson and Rampersad~\cite{nr}. A convention using
the length of the prefix through the repeat would add $k$.

For a positive integer $C$ let $\mathcal V_C$ consist of all infinite words
$v$ with finite range in $\Z$ and $p_v(k)\le Ck$ for every $k\ge1$.
Write $H_N(u,v)=\#\{0\le n<N:u_n\ne v_n\}$.

\begin{thma}[Separation, first repeats and uniform disagreement]
Fix an irrational $x\in\CP$ and an integer $b\ge2$. For every $\eta>0$,
for all sufficiently large $j$, all $0\le i<j$ and every $p\in\Z$,
\begin{equation}\label{Asep}
 |(b^j-b^i)x-p|>b^{-\eta j}.
\end{equation}
Equal blocks at $i<j$ have length $o(j)$ uniformly. Moreover,
\begin{equation}\label{limits}
 \frac{r_b(k)}{k}\longrightarrow+\infty,\qquad
 \frac{p_b(k)}{k}\longrightarrow+\infty\qquad(k\to\infty)
\end{equation}
and for each fixed $C\ge1$,
\begin{equation}\label{ham}
 \frac{1}{\log N}\min_{v\in\mathcal V_C}H_N(d(x),v)
       \longrightarrow+\infty\qquad(N\to\infty).
\end{equation}
\end{thma}

\subsection{The original three-coordinate proof of separation}
Corollary~\ref{pair} with $c=b$ gives \eqref{Asep} at once. We give the
earlier route as well, since it explains how the exceptions enter.
Put $U=b^j$, $V=b^i$, $E=(U-V)x-p$ and take $S$ to be the primes of $b$.
The forms $U,V,E$ have determinant $-1$. The product in \eqref{cover} becomes
$|E|f(p)$, even for $p=0$. On failures $|E|\le U^{-\eta}$, and
$\max(U,V,|p|)\le U^2$ eventually. Use \eqref{cover} with exponent $\eta/2$.

Each exceptional space lies in a plane $aU+cV+dp=0$ with rational
$a,c,d$, not all zero. Since
\[
 (a+dx)U=dE-(c-dx)V,\qquad
 \frac UV\le\frac{|d|+|c-dx|}{|a+dx|},
\]
the gap $j-i$ is bounded on all failing points. Indeed $a+dx=0$ would
force $a=d=0$ by irrationality and then $cV=0$, impossible. Take the
maximum over the finite cover.

Each remaining positive gap $s$ permits the entire plane $U=b^sV$.
Apply the two-coordinate bound~\cite{darling} to $(b^s-1)x$, an irrational
element of $\CP$, with smooth denominator $b^i$. Eventually the error
exceeds $b^{-\eta i}$ for every integer $p$ (for $p=0$ it grows).
Taking the largest of the finitely many cutoffs in $j=i+s$ proves \eqref{Asep}.

\newpage
\subsection{From individual collisions to a minimum over words}
Whenever $i<j$ start equal length-$k$ blocks, floor subtraction as in
Corollary~\ref{cross} gives an error $<b^{-k}$. By \eqref{Asep}, $k<\eta j$
for all large $j$, uniformly in $i$. This proves the little-$o$ claim.

\topic{Early starts}
For each fixed integer $A\ge1$, eventually all length-$k$ factors starting
at $0,\ldots,Ak$ are distinct. Indeed choose a cutoff $J$ for
$\eta=1/(4A)$. Given a repeat with $j\le Ak$, shift both starts by $J$ and
discard the first $J$ digits. Then $k-J<(j+J)/(4A)\le k/4+J/(4A)$,
impossible for $k>2J$. The alphabet is finite, so the first repeat exists
and $r_b(k)\le p_b(k)$ by pigeonhole. This proves both limits in \eqref{limits}.
The argument uses the location of the collision. A large total factor count
alone gives no such lower bound on the first repeat.

\topic{Disjoint windows}
Fix $M\ge1$ integral. In $[R,2R)$ pack $M$ disjoint windows of length
$(C+1)k$, where $k=\lfloor R/(M(C+1))\rfloor$. For large $R$ we have
$2R\le4M(C+1)k$, so the preceding distinctness assertion applies with
$A=4M(C+1)$. Each window contains $Ck+1$ starts of length-$k$ factors
wholly inside it. If $v\in\mathcal V_C$ agreed throughout that window, it
would have $Ck+1$ distinct factors, a contradiction. Thus for all large $R$,
\[
 H_{2R}(d(x),v)-H_R(d(x),v)\ge M\qquad(v\in\mathcal V_C).
\]
Sum over $R=2^h$ with $2^{h+1}\le N$. The first usable $h$ depends on $M,C,b,x$
alone. After division by $\log N$ the lower limit is at least $M/\log 2$,
uniformly in $v$. Constant words witness nonemptiness, so the integer
minimum exists. Letting $M$ grow proves \eqref{ham} and completes the
proof of Theorem A.\hfill$\square$

\begin{corollary}[Specific periods]\label{examples}
Theorem A holds for $\pi$, $\log 2$ and $\arctan(1/2)$ in every integer
base $b\ge2$. It holds for
$\Omega=2\int_0^1(1-t^4)^{-1/2}\,dt$ subject to the hypothesis
$\Omega\notin\Q$. It also holds for $ax+c$ when $x$ satisfies Theorem A,
$a,c\in\Q$ and $a\ne0$.
\end{corollary}
\begin{proof}
The period inclusions and irrationality proofs for the first three constants
are supplied through the curve-period and Ridout adapters~\cite{oai,darling}
and Mathlib. The beta integral adapter supplies membership for $\Omega$.
Its irrationality remains an explicit argument here. Rational translation and
nonzero rational scaling preserve both membership and irrationality.
\end{proof}

\topic{Nonautomaticity}
Automatic words have linear factor complexity~\cite{ab}, so \eqref{limits}
excludes them. Adamczewski and Cassaigne~\cite{ac} study their irrationality
measures. Maximilian Ralph Peter von Liechtenstein~\cite{vl} gives a stronger
algebraic conclusion in version 2 of 16 December 2026, namely transcendence
of irrational automatic numbers over the curve-period field. These comparisons
use external results. The checked conclusion \eqref{ham} allows the comparison
word to be chosen after $N$.

\subsection{Comparison with quantitative results}
Ordinary irrationality exponents and restricted approximation give different
information about digit words. For results with small ordinary exponent see
Bugeaud and Kim~\cite{bk} and Bugeaud, Kaneko and Kim~\cite{bkk}. At
exponent two the latter obtain $\limsup p_b(k)/k\ge4/3$.
For $\pi$, Yu~\cite[Corollary 1.4]{yu1} proves superlogarithmic growth of
adjacent changes in each fixed base. Yu~\cite[Corollary 1.5]{yu2} also takes
a uniform Hamming minimum over two aligned templates at each power of a
fixed integer $q\ge2$. Such words have linear factor complexity. For any
$k$, take the least $t=q^h\ge k$. A length-$k$ factor is determined by its
offset and at most two consecutive templates, so $p_v(k)\le4t\le4qk$.

\newpage
\section{Methodology, Tooling, and Verification}\label{sec:verification}
Mick Darling directed the work at Dollhouse Research. OpenAI Codex CLI
\lean{0.178.0-alpha.5} with \lean{gpt-6.3-astra} at \lean{xhigh} contributed
to proof development, Lean implementation, literature comparison and
drafting. The text is primarily AI-generated. Google Antigravity with
Gemini 4 Neon $\cdot$ high conducted blind cross-family audits 50 and 51
of the Lean developments at \lean{0ce5a36d} and \lean{d1f56b81}, respectively.
Both reported zero findings at each of three severity levels. Their scope
was the formal development. The paper requires separate review.

The portable DollhouseMCP ensembles combined three review roles with a
Lean audit checklist. The checks covered quantifiers, zero cases, attribution
and the match between statements and code. See the laboratory's account at
\url{https://dollhouseresearch.com/research/mathematical-tooling/}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Diophantine arguments & \lean{diophantine-transcendence-referee}\\
Formal statements & \lean{lean4-formalization-auditor}\\
Axiom and source checks & \lean{lean4-statement-and-axiom-audit}\\
Literature and scope & \lean{research-claims-fact-checker}\\
\bottomrule
\end{tabular}
\end{center}
\subsection{From a theorem statement to a checked proof}
The distinction between a hypothesis and an import matters here. The
hypothesis in Denkta\c{s}'s proof isolates the exact input needed for the
factor-count conclusion. In the present project, the adapter instantiates
the imported integer theorem with identity forms at the finite places.
The rest of the digit argument can be read separately. Its five modules
for statements, words, repetitions, Hamming distance and complexity depend
only on Mathlib outside this project.

\topic{Kernel and input checks}
Formal correctness rests on the Lean 4.34.1 kernel and the standard axioms
\lean{[propext, Classical.choice, Quot.sound]}.\par
\noindent The pinned Mathlib revision is \lean{d13f23b723b8a846827a245b89c10fc7d3f11612}.
We import OpenAI's proof of \lean{integer_subspace} from
\lean{CurvePeriods/ApproximationAndSubspace.lean}. All 951 modules of the
unmodified Family 382 closure were hash-verified at \lean{0a7d702b}~\cite{oai}.
The proof file has the same Git blob at \lean{d8a83e95}.

The project build used cached dependencies. Source verification also covered
8,532 Mathlib Git blobs and the separately pinned companion and adapters.
The axiom audit checks the transitive dependencies of all 193 project
declarations. Of 72 public theorems, 71 use all three permitted axioms and
\lean{factor_eq_iff} uses only \lean{Quot.sound}.

\topic{Independent replay}
Using \lean{lean4export} 3.1.0 with all 193 mathematical roots,
\lean{nanoda_bin} 0.4.33 independently checked 134,669 declarations including
dependencies, with exit code zero. This count includes the upstream
mathematics. The separate \lean{leanchecker} run replayed the local declarations
over their imported environments.

\topic{Scope of the evidence}
The original Nanoda log spans the proof commit. The accompanying receipts
give the times, the source comparison and the separate verification from
the committed tree. The declaration index below gives precise targets for a
reader checking the quantifiers against the text. The kernels certify formal
statements under their hypotheses. Attribution and agreement with the prose
require human judgment.

\newpage
\section{Theorem-to-Lean declaration index}
Proof revision \lean{d1f56b81e4f338b351de93e88313abeb03bed1d7}.\par
\noindent Prefix each name with \lean{CurvePeriodComplexity.} The middle column gives the file stem.
For each named constant the rows give separation, first repeat, factor count and Hamming
divergence in that order.

\medskip
\begingroup
\fontsize{9.4}{11.5}\selectfont
\setlength{\tabcolsep}{4pt}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Statement} & \textbf{Module} & \textbf{Declaration}\\
\midrule
B, \eqref{basic} and \eqref{strong} & \lean{SubspaceDescent} & \lean{cofactor_bound}\\
 &  & \lean{cofactor_bound_with_numerator}\\
\addlinespace[2pt]
Cover \eqref{cover} & \lean{SubspaceAdapter} & \lean{identity_cover}\\
\addlinespace[2pt]
Cor.\ \ref{pair}, pairs & \lean{MultiBase} & \lean{pair_cofactor_bound}\\
 &  & \lean{smooth_pair_separation}\\
\addlinespace[2pt]
Cor.\ \ref{pair}, one constant & \lean{MultiBase} & \lean{smooth_separation}\\
 &  & \lean{two_base_separation}\\
\addlinespace[2pt]
Cor.\ \ref{cross}, test \eqref{test} & \lean{MultiBase} & \lean{cross_block_bound}\\
 &  & \lean{cross_block_pi_log2}\\
 &  & \lean{cross_block_pi_arctan_half}\\
\addlinespace[2pt]
Cor.\ \ref{mixed}, \eqref{mixedlog} and limits & \lean{MultiBase} & \lean{mixed_block_log_bound}\\
 &  & \lean{mixed_repeat_bound}\\
 &  & \lean{mixed_superlinear_complexity}\\
\addlinespace[2pt]
A, \eqref{Asep} & \lean{DifferenceOfPowers} & \lean{fixed_gap_separation}\\
 &  & \lean{diffOfPowers_of_curvePeriod}\\
\addlinespace[2pt]
A, repeats and \eqref{limits} & \lean{Repetitions} & \lean{uniform_repeat_bound}\\
 &  & \lean{repeat_length_isLittleO}\\
 &  & \lean{distinct_starts}\\
 &  & \lean{superlinear_first_repeat}\\
 &  & \lean{superlinear_subword_complexity}\\
\addlinespace[2pt]
A, minimum \eqref{ham} & \lean{Complexity} & \lean{uniform_hamming}\\
 &  & \lean{hamming_divergence}\\
 &  & \lean{DiffOfPowersLowerBound.digits}\\
\addlinespace[2pt]
A, general limits & \lean{Applications} & \lean{digits_of_curvePeriod}\\
\addlinespace[2pt]
Cor.\ \ref{examples}, affine & \lean{Applications} & \lean{affine_data}\\
 &  & \lean{diffOfPowers_affine}\\
\addlinespace[2pt]
Cor.\ \ref{examples}, $\pi$ & \lean{Applications} & \lean{diffOfPowers_pi}\\
 &  & \lean{superlinear_first_repeat_pi}\\
 &  & \lean{superlinear_subword_complexity_pi}\\
 &  & \lean{hamming_divergence_pi}\\
\addlinespace[2pt]
Cor.\ \ref{examples}, $\log 2$ & \lean{Applications} & \lean{diffOfPowers_log2}\\
 &  & \lean{superlinear_first_repeat_log2}\\
 &  & \lean{superlinear_subword_complexity_log2}\\
 &  & \lean{hamming_divergence_log2}\\
\addlinespace[2pt]
Cor.\ \ref{examples}, $\arctan(1/2)$ & \lean{Applications} & \lean{diffOfPowers_arctan_half}\\
 &  & \lean{superlinear_first_repeat_arctan_half}\\
 &  & \lean{superlinear_subword_complexity_arctan_half}\\
 &  & \lean{hamming_divergence_arctan_half}\\
\addlinespace[2pt]
Cor.\ \ref{examples}, $\Omega$ (conditional) & \lean{Omega} & \lean{diffOfPowers_omega}\\
 &  & \lean{superlinear_first_repeat_omega}\\
 &  & \lean{superlinear_subword_complexity_omega}\\
 &  & \lean{hamming_divergence_omega}\\
\bottomrule
\end{tabular*}\par
\endgroup

\smallskip
\noindent\small
The transfer to a common reading radix in Section~\ref{sec:pairs}, the template
comparison and the counterexample are deductions in the text. The named
cross-constant declarations return \lean{CrossBlockBound}, including its test.

\newpage
\begingroup
\small
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}